\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\dd}{\mathrm{dd}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\title{The Down-Up-Down-Up conjecture for double descents}
\hypersetup{pdftitle={The Down-Up-Down-Up conjecture for double descents},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 3, 26 December 2026}
\maketitle
\begin{abstract}
A permutation $w$ of $\{1,\dots,n\}$ has a double descent at $i$ if $w_{i-1}>w_i>w_{i+1}$. Let $\dd(\{i\};n)$ be the number of permutations whose only double descent is at $i$. In 2019, Zhu conjectured that for $2\le i<n/2$ these numbers go down and up in turn: $\dd(\{i\};n)>\dd(\{i+1\};n)$ if $i$ is even, and $\dd(\{i\};n)<\dd(\{i+1\};n)$ if $i$ is odd. We prove this conjecture. Zhu also conjectured that the quotients $\dd(\{i\};n)/\dd(\{i+1\};n)$ come closer to $1$ when $i$ increases by $2$. We show that this is true with exactly one exception, $i=2$ and $n=7$. The proofs are elementary and use only rational arithmetic, and they are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $w=w_1w_2\cdots w_n$ be a permutation of $\{1,\dots,n\}$. A \emph{double descent} of $w$ is a place $i$ with $2\le i\le n-1$ and $w_{i-1}>w_i>w_{i+1}$. For a set $I$ of places, let $\dd(I;n)$ be the number of permutations of $\{1,\dots,n\}$ whose set of double descents is $I$. Zhu~\cite{zhu} studied these numbers, gave a recursion for $\dd(\{i\};n)$, and stated several conjectures. One of them~\cite[Conjecture~6.2]{zhu} is called the ``down up down up'' conjecture. We prove it.

\begin{theorem}\label{thm:main}
Let $i\ge2$ and $n>2i$. If $i$ is even, then $\dd(\{i\};n)>\dd(\{i+1\};n)$. If $i$ is odd, then $\dd(\{i\};n)<\dd(\{i+1\};n)$.
\end{theorem}

For example, the numbers $\dd(\{i\};9)$ for $i=2,\dots,8$ are
\[
20845,\ 18261,\ 22419,\ 20521,\ 22419,\ 18261,\ 20845 .
\]
If we reverse a permutation and replace each $w_i$ by $n+1-w_i$, we get $\dd(\{i\};n)=\dd(\{n+1-i\};n)$. So the pattern is reflected in the second half, and the condition $n>2i$ in Theorem~\ref{thm:main} is natural.

Zhu's next conjecture \cite[Conjecture~6.3]{zhu} is about the quotients
\[
 r_i=\frac{\dd(\{i\};n)}{\dd(\{i+1\};n)} .
\]
For $2\le i<n/2$, Theorem~\ref{thm:main} says that $r_i>1$ if $i$ is even and $r_i<1$ if $i$ is odd. The conjecture says that the quotients come closer to $1$: for $i<\lceil n/2\rceil-1$ we have $r_i>r_{i+2}$ if $i$ is even, and $r_i<r_{i+2}$ if $i$ is odd. For $i=1$ this is clear, because $\dd(\{1\};n)=0$. The condition on $i$ is equivalent to $n>2i+2$.

\begin{theorem}\label{thm:quot}
Let $i\ge2$, $n>2i+2$, and $(i,n)\ne(2,7)$. If $i$ is even, then $r_i>r_{i+2}$. If $i$ is odd, then $r_i<r_{i+2}$. For $(i,n)=(2,7)$ this is false: $r_2=\frac{426}{363}<\frac{462}{363}=r_4$.
\end{theorem}

\medskip
\noindent\textbf{Related work.} H\"anni~\cite{hanni} studied permutations without $k$ consecutive descents and proved several of Zhu's conjectures. He also gave a partial result on the conjecture above: by numerical integration, he obtained the first inequalities for all sufficiently large $n$ \cite[Theorem~5.7]{hanni}. We did not find any other result on these two conjectures.

\medskip
\noindent\textbf{Idea of the proof.} Let $a_n=\dd(\emptyset;n)$ and $f_n=a_n/n!$. We write the difference $\dd(\{i\};n)-\dd(\{i+1\};n)$ as an explicit double sum in the numbers $f_m$ (Section~\ref{sec:formula}). Each term contains a difference $s_{m}-s_{m'}$ of the ratios $s_m=f_{m-1}/f_m$. The numbers $s_m$ converge very regularly: the consecutive differences change sign and become smaller by a factor close to $2$ in each step (Section~\ref{sec:ratio}). For $i\ge10$, the four largest terms then determine the sign of the double sum. For $i\le9$ we use a finite computation and an interval estimate (Section~\ref{sec:sign}). For Theorem~\ref{thm:quot} we need an upper and a lower bound for the double sum, and we use its ten largest terms (Section~\ref{sec:quot}).

\section{A formula for the difference}\label{sec:formula}
Let $c_0,c_1,c_2,\dots$ be the sequence $1,-1,0,1,-1,0,\dots$ with period $3$. We use that three consecutive terms have the sum $0$. We say that a word is \emph{free} if it has no double descent, and \emph{decreasing} if each letter is larger than the next one. The empty word and words with one letter are free and decreasing. For a statement $P$ let $[P]=1$ if $P$ is true, and $[P]=0$ otherwise.

\begin{lemma}\label{lem:word}
Let $u=u_1\cdots u_m$ be a word with different letters.
\begin{enumerate}
\item[\textup{(a)}] If $m\ge1$, then $\displaystyle\sum_{j=0}^{m}c_j\,[u_1\cdots u_{m-j}\text{ is free}]\,[u_{m-j+1}\cdots u_m\text{ is decreasing}]=0$.
\item[\textup{(b)}] Let $x$ be a letter that is not in $u$. Then
\[
\sum_{j=0}^{m}c_j\,[u_1\cdots u_{m-j}\text{ is free}]\,[u_{m-j+1}\cdots u_m\,x\text{ is decreasing}]=[u\text{ is free, and }m=0\text{ or }u_m<x].
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $r\ge1$ be the length of the longest decreasing suffix of $u$. The terms with $j>r$ are $0$. For $j\le r-3$, the prefix $u_1\cdots u_{m-j}$ ends with three decreasing letters, so the term is $0$. Let $\max(0,r-2)\le j\le r$. Then the prefix $u_1\cdots u_{m-j}$ contains at most the first two letters of the suffix. Neither of these letters is the last letter of three decreasing letters: if there is a letter before the suffix, then it is smaller than the first letter of the suffix, by the choice of $r$. So all these prefixes are free or none of them is free. The sum of the corresponding $c_j$ is $c_0+c_1=0$ if $r=1$, and a sum of three consecutive terms if $r\ge2$.

(b) For $m=0$ both sides are $1$. Let $m\ge1$. If $u_m<x$, then only the term with $j=0$ can be nonzero, and it is equal to $[u\text{ is free}]$. If $u_m>x$, then $u_{m-j+1}\cdots u_m\,x$ is decreasing if and only if $u_{m-j+1}\cdots u_m$ is decreasing, and the sum is $0$ by~(a).
\end{proof}

By reversing the words, we get the analogous statement for a word $xu_1\cdots u_m$ and its decreasing prefixes.

Consider a random permutation of $\{1,\dots,n\}$ with the uniform distribution. Then $f_n$ is the probability that it is free, and in particular $f_0=1$. If we cut the permutation into blocks of fixed lengths, then the relative orders of the letters in the blocks are independent and uniformly distributed. A block of length $m$ is decreasing with probability $1/m!$. So Lemma~\ref{lem:word}(a) gives
\begin{equation}\label{eq:rec}
\sum_{j=0}^{n}\frac{c_j}{j!}\,f_{n-j}=0\qquad(n\ge1).
\end{equation}
This is equivalent to the known generating function of the numbers $a_n$; see \cite{en} and \cite[Section~2]{zhu}.

\begin{proposition}\label{prop:formula}
Let $w_{jk}=\dfrac{c_jc_k}{(j+k+3)!}$. For $a,b\ge0$ and $n=a+b+3$ we have
\[
\frac{\dd(\{a+2\};n)}{n!}=\sum_{j=0}^{a}\sum_{k=0}^{b}w_{jk}\,f_{a-j}\,f_{b-k}.
\]
\end{proposition}
\begin{proof}
Write the permutation as $u\,xyz\,v$, where $u$ has $a$ letters and $v$ has $b$ letters. The place of $y$ is $a+2$. It is the only double descent if and only if $x>y>z$, the words $u$ and $v$ are free, the last letter of $u$ (if there is one) is smaller than $x$, and the first letter of $v$ (if there is one) is larger than $z$. We apply Lemma~\ref{lem:word}(b) to $ux$ and its reversed form to $zv$, and we multiply the two sums. The term with the indices $j,k$ is $c_jc_k$ if the first $a-j$ letters form a free word, the next $j+k+3$ letters are decreasing, and the last $b-k$ letters form a free word. Otherwise it is $0$. The probability of this event is $f_{a-j}f_{b-k}/(j+k+3)!$.
\end{proof}

All numbers $f_n$ are positive. Let
\[
 s_0=0,\qquad s_n=\frac{f_{n-1}}{f_n}\quad(n\ge1).
\]

\begin{proposition}\label{prop:E}
Let $i\ge2$ and $n\ge i+2$, and put $p=i-1$ and $q=n-i-1$. Then
\[
\frac{\dd(\{i\};n)-\dd(\{i+1\};n)}{n!}=E(p,q):=\sum_{j=0}^{p}\sum_{k=0}^{q}w_{jk}\,f_{p-j}\,f_{q-k}\,(s_{p-j}-s_{q-k}).
\]
\end{proposition}
\begin{proof}
We have $f_{p-j}s_{p-j}=f_{p-1-j}$ for $j<p$, and this product is $0$ for $j=p$. So the part of $E(p,q)$ with $s_{p-j}$ is the double sum of Proposition~\ref{prop:formula} for $a=p-1=i-2$ and $b=q$. In the same way, the part with $s_{q-k}$ is the double sum for $a=p=i-1$ and $b=q-1$.
\end{proof}

The condition $n>2i$ is equivalent to $p<q$. So Theorem~\ref{thm:main} follows from the next theorem.

\begin{theorem}\label{thm:sign}
For $1\le p<q$ we have $(-1)^{p+1}E(p,q)>0$.
\end{theorem}

\section{The ratios \texorpdfstring{$s_n$}{s\_n}}\label{sec:ratio}
Let $d_n=s_n-s_{n-1}$ for $n\ge1$. In this section we show the following.

\begin{proposition}\label{prop:kappa}
Let $n\ge9$. Then $d_n\ne0$ and $d_{n+1}=-\kappa_nd_n$ with $0.47\le\kappa_n\le0.53$. Moreover, $1.208\le s_n\le1.2115$, and
\begin{equation}\label{eq:dom}
|s_n-s_m|\le\tfrac{11}{10}\left(\tfrac52\right)^{n-m}|d_n|\qquad(0\le m\le n).
\end{equation}
For all $m\ge0$ we have $s_m\le\frac{17}{14}$, and for $n\ge18$ we have $1.209191\le s_n\le1.209206$.
\end{proposition}

The following remark explains this behavior, but we do not use it. By~\eqref{eq:rec}, the generating function of the $f_n$ is $1/V(x)$ with
\[
V(x)=\sum_{j\ge0}\frac{c_j}{j!}x^j=\frac{2}{\sqrt3}\,e^{-x/2}\cos\Bigl(\frac{\sqrt3}{2}x+\frac{\pi}{6}\Bigr).
\]
The zeros of $V$ are $(3k+1)\rho$ for integers $k$, where $\rho=\frac{2\pi}{3\sqrt3}=1.2092\ldots$. The two zeros with the smallest absolute values are $\rho$ and $-2\rho$. So $s_n$ converges to $\rho$, and the error is asymptotically a constant times $(-1/2)^n$.

To prove Proposition~\ref{prop:kappa} with rational numbers only, we multiply $V$ by a polynomial such that the product is close to $(1-x/\rho)(1+x/(2\rho))$. Let $N(x)=\sum_{i=0}^{14}N_ix^i$, where $10^{11}N_0,\dots,10^{11}N_{14}$ are the integers
\begin{gather*}
100000000000,\ 58621732432,\ 24449468105,\ 7782801439,\ 2179179367,\ 546840200,\ 129545576,\\
29054605,\ 6387414,\ 1347558,\ 286436,\ 54131,\ 9337,\ 1265,\ 124,
\end{gather*}
and let $\sum_jg_jx^j=N(x)V(x)$. We found these numbers by linear programming. For $m\ge12$ we have $\frac{1}{m!}\le\frac{12^{12}}{12!}\,12^{-m}$, and so $|g_j|\le\frac{12^{12}}{12!}\sum_{i=0}^{14}|N_i|\,12^{i-j}$ for $j\ge26$. With this bound for $j\ge26$ and an exact computation for $j\le25$ we get
\begin{equation}\label{eq:g}
g_0=1,\quad |g_1+0.413782675|\le10^{-8},\quad |g_2+0.341722645|\le10^{-8},\quad \sum_{j\ge3}|g_j|\left(\tfrac{85}{28}\right)^j\le0.05653 .
\end{equation}
Note that $\frac{85}{28}=\frac{17}{14}\cdot\frac52$. From~\eqref{eq:rec} we get
\begin{equation}\label{eq:grec}
\sum_{j=0}^{m}g_j\,f_{m-j}=0\qquad(m\ge15).
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:kappa}]
For $n\le18$ all statements are checked by exact computation, and we have $|d_{18}|<3.4\cdot10^{-6}$. We prove by induction on $n\ge18$ that $d_n\neq0$, that $f_m>0$ and $s_m\le\frac{17}{14}$ for all $m\le n$, that~\eqref{eq:dom} holds, and that
\begin{equation}\label{eq:near}
|s_n-s_{18}|+2|d_n|\le7\cdot10^{-6}.
\end{equation}
In the induction step we also find $\kappa_n$. Since $1.20919\leq s_{18}\le1.20920$, inequality~\eqref{eq:near} gives the bounds for $s_n$; the bounds with six decimals follow in the same way from the exact value of $s_{18}$.

Suppose that this holds for $n$. Then $f_{n-i}\le(\frac{17}{14})^if_n$ for $i\le n$. By~\eqref{eq:grec} with $m=n+1$,
\[
\frac{f_{n+1}}{f_n}=-g_1-g_2s_n-\sum_{j=3}^{n+1}g_j\frac{f_{n+1-j}}{f_n}.
\]
By~\eqref{eq:g}, the absolute value of the last sum is at most $\sum_{j\ge3}|g_j|(\frac{17}{14})^{j-1}\le\frac{14}{17}(\frac25)^3\cdot0.05653<0.003$. So $\frac{14}{17}\le f_{n+1}/f_n\le0.83$. This gives $f_{n+1}>0$ and $\frac{1}{0.83}\le s_{n+1}\le\frac{17}{14}$.

We also have $\sum_{j=0}^{n+1}g_jf_{n+1-j}s_{n+1-j}=0$: the term with $j=n+1$ is $0$, and the other terms give~\eqref{eq:grec} for $m=n$. We subtract $s_n$ times~\eqref{eq:grec} for $m=n+1$ and get
\[
\sum_{j=0}^{n+1}g_j\,f_{n+1-j}\,(s_{n+1-j}-s_n)=0 .
\]
The terms with $j=0,1,2$ are $f_{n+1}d_{n+1}$, $0$, and $-g_2f_{n-1}d_n$. Since $f_{n-1}/f_{n+1}=s_ns_{n+1}$, we obtain
\[
d_{n+1}=g_2\,s_ns_{n+1}\,d_n-\sum_{j=3}^{n+1}g_j\,\frac{f_{n+1-j}}{f_{n+1}}\,(s_{n+1-j}-s_n).
\]
By~\eqref{eq:dom} with $m=n+1-j$ and by~\eqref{eq:g}, the absolute value of the last sum is at most
\[
\sum_{j\ge3}|g_j|\left(\tfrac{17}{14}\right)^j\tfrac{11}{10}\left(\tfrac52\right)^{j-1}|d_n|\le\tfrac{11}{25}\cdot0.05653\,|d_n|<0.0249\,|d_n| .
\]
Moreover, $1.456\le s_ns_{n+1}\le1.4685$, so $-g_2s_ns_{n+1}$ is between $0.4975$ and $0.5019$. Hence $d_{n+1}=-\kappa_nd_n$ with $0.47\le\kappa_n\le0.53$, and $d_{n+1}\ne0$.

It remains to prove~\eqref{eq:near} and~\eqref{eq:dom} for $n+1$. The left side of~\eqref{eq:near} for $n+1$ is at most $|s_n-s_{18}|+3|d_{n+1}|\le|s_n-s_{18}|+2|d_n|$. Inequality~\eqref{eq:dom} for $n+1$ is clear for $m=n+1$ and for $m=n$. For $m<n$ let $B=(\frac52)^{n-m}\ge\frac52$. Then
\[
|s_{n+1}-s_m|\le|d_{n+1}|+\tfrac{11}{10}B|d_n|\le\Bigl(1+\tfrac{11}{10}\cdot\tfrac{B}{0.47}\Bigr)|d_{n+1}|\le\tfrac{11}{10}\cdot\tfrac52B\,|d_{n+1}|,
\]
because $\frac{11}{10}B\bigl(\frac52-\frac1{0.47}\bigr)\ge1$.
\end{proof}

Since $d_9>0$, the sign of $d_n$ is $(-1)^{n+1}$ for all $n\ge9$. We need two consequences.

\begin{lemma}\label{lem:z}
Let $n\ge9$ and $r\ge0$. Then $s_n-s_{n+r}=z\,d_n$ with $0\le z\le0.53$. If $r\ge1$, then $z\ge0.2209$ and $|d_{n+r}|\le0.53\,|d_n|$.
\end{lemma}
\begin{proof}
For $r=0$ we have $z=0$. For $r\ge1$ we have $s_n-s_{n+r}=-d_{n+1}+(s_{n+1}-s_{n+r})=-d_{n+1}(1-z')=\kappa_n(1-z')d_n$, where $s_{n+1}-s_{n+r}=z'd_{n+1}$. By induction $0\le z'\le0.53$, so $0.47\cdot0.47\le z\le0.53$. The last statement is clear.
\end{proof}

\begin{lemma}\label{lem:U}
Let $n\ge9$ and $0\le j\le n$. Then $|s_{n-j}-s_n|\le U_j|d_n|$ with $U_0=0$, $U_1=1$, $U_3=3.6$, $U_4=6.5$, and $U_j=\frac{11}{10}(\frac52)^j$ for all other $j$.
\end{lemma}
\begin{proof}
For $j\ne3,4$ this follows from~\eqref{eq:dom} and the definition of $d_n$. For $j=3,4$ and $n=9,10,11$ we compute the numbers. Let $n\ge12$, and let $\alpha,\beta,\gamma$ be the inverses of $\kappa_{n-1},\kappa_{n-2},\kappa_{n-3}$. They are between $1.88$ and $2.13$. We have $d_{n-1}=-\alpha d_n$, $d_{n-2}=\alpha\beta d_n$, and $d_{n-3}=-\alpha\beta\gamma d_n$. So $s_n-s_{n-3}=(1+\alpha(\beta-1))d_n$ and $s_n-s_{n-4}=(1-\alpha(1+\beta(\gamma-1)))d_n$, and the two bounds follow.
\end{proof}

\section{The sign of the double sum}\label{sec:sign}
In this section we prove Theorem~\ref{thm:sign}. Let $1\le p<q$.

\subsection*{The case $p\ge9$}
We divide $E(p,q)$ by $f_pf_qd_p$. The sign of $d_p$ is $(-1)^{p+1}$, so we must show that
\[
\frac{E(p,q)}{f_pf_qd_p}=\sum_{j=0}^{p}\sum_{k=0}^{q}t_{jk}>0,\qquad
t_{jk}=w_{jk}\,\frac{f_{p-j}}{f_p}\,\frac{f_{q-k}}{f_q}\,\frac{s_{p-j}-s_{q-k}}{d_p}.
\]
By Lemma~\ref{lem:z} we have $s_p-s_q=z\,d_p$ and $s_p-s_{q-1}=y\,d_p$ with $0.2209\le z\le0.53$ and $0\le y\le0.53$. Since $s_{p-1}=s_p-d_p$, the four terms with $j,k\le1$ have the sum
\[
\frac{z}{6}-\frac{s_q\,y}{24}+\frac{s_p(1-z)}{24}-\frac{s_ps_q(1-y)}{120}.
\]
With $1.208\le s_p,s_q\le1.2115$ we see that this is at least $0.043$: the coefficient of $z$ is $\frac{1}{6}-\frac{s_p}{24}>0$, so we may put $z=0.2209$. Then the expression is linear in each of the variables $s_p,s_q,y$, and it is enough to check the eight corners.

For the other terms we use $f_{p-j}/f_p\le(\frac{17}{14})^j$ and $f_{q-k}/f_q\le(\frac{17}{14})^k$. By Lemmas~\ref{lem:z} and~\ref{lem:U},
\[
|s_{p-j}-s_{q-k}|\le|s_{p-j}-s_p|+|s_p-s_q|+|s_q-s_{q-k}|\le(U_j+0.53+0.53\,U_k)\,|d_p| .
\]
So $|t_{jk}|\le M_{jk}$ with
\[
M_{jk}=\frac{|c_jc_k|}{(j+k+3)!}\left(\tfrac{17}{14}\right)^{j+k}(U_j+0.53+0.53\,U_k).
\]
We have $U_j+0.53+0.53\,U_k\le\frac94(\frac52)^{j+k}$, and $(\frac{85}{28})^m/(m+3)!\le3^{-m}$ for $m\ge10$. So $M_{jk}\le\frac94\cdot3^{-j-k}$ if $j+k\ge10$. Since $\sum_{j\ge10}\sum_{k\ge0}3^{-j-k}=\frac94\cdot3^{-10}$, the sum of all $M_{jk}$ with $j\ge10$ or $k\ge10$ is at most $2\cdot\frac94\cdot\frac94\cdot3^{-10}<0.0002$. An exact computation shows that the sum of all $M_{jk}$ except the four with $j,k\le1$ is at most $0.032$. So the quotient $E(p,q)/(f_pf_qd_p)$ is at least $0.011$.

\subsection*{The case $p\le8$}
For $q\le25$ we compute $E(p,q)$ exactly. Let $q\ge26$. We write
\[
E(p,q)=\sum_{k=0}^{q}\bigl(A_k\,f_{q-k}-B_k\,f_{q-k}s_{q-k}\bigr),\qquad
A_k=\sum_{j=0}^{p}w_{jk}f_{p-j}s_{p-j},\quad B_k=\sum_{j=0}^{p}w_{jk}f_{p-j}.
\]
Let $\ell=1.209191$ and $h=1.209206$. For $k\le8$, the numbers $s_{q-k},\dots,s_q$ are in $[\ell,h]$ by Proposition~\ref{prop:kappa}. So $f_{q-k}/f_q\in[\ell^k,h^k]$ and $f_{q-k}s_{q-k}/f_q\in[\ell^{k+1},h^{k+1}]$. Hence the terms with $k\le8$, multiplied by $(-1)^{p+1}/f_q$, have a sum that is at least
\[
\sum_{k=0}^{8}\Bigl((-1)^{p+1}(A_k\ell^k-B_k\ell^{k+1})-|A_k|(h^k-\ell^k)-|B_k|(h^{k+1}-\ell^{k+1})\Bigr).
\]
This is a rational number for each $p$, and it is larger than $10^{-5}$ for $p=1,\dots,8$. For $k\ge9$ we have $|A_k|,|B_k|\le\frac{9}{(k+3)!}$, because the sums have at most nine terms, $|w_{jk}|\le\frac1{(k+3)!}$, and all numbers $f_m$ and $f_ms_m$ are between $0$ and $1$. So the absolute value of the $k$-th term is at most $\frac{9}{(k+3)!}\bigl(1+\frac{17}{14}\bigr)\bigl(\frac{17}{14}\bigr)^kf_q$, and the sum of these bounds over all $k\ge9$ is less than $10^{-5}f_q$. This completes the proof of Theorem~\ref{thm:sign}, and so of Theorem~\ref{thm:main}.

\section{The quotients}\label{sec:quot}
In this section we prove Theorem~\ref{thm:quot}. For $a,b\ge0$ let $S(a,b)$ be the double sum in Proposition~\ref{prop:formula}, so that $\dd(\{a+2\};n)=n!\,S(a,b)$ for $n=a+b+3$. Let $p=i-1$ and $q=n-i-1$. The condition $n>2i+2$ is equivalent to $q\ge p+3$. The numbers $\dd(\{i\};n),\dots,\dd(\{i+3\};n)$ are equal to $n!$ times
\[
 S(p-1,q),\quad S(p,q-1),\quad S(p+1,q-2),\quad S(p+2,q-3).
\]
By Proposition~\ref{prop:E}, $E(p,q)=S(p-1,q)-S(p,q-1)$ and $E(p+2,q-2)=S(p+1,q-2)-S(p+2,q-3)$. Hence
\begin{multline*}
S(p-1,q)\,S(p+2,q-3)-S(p,q-1)\,S(p+1,q-2)\\
=S(p+1,q-2)\,E(p,q)-S(p-1,q)\,E(p+2,q-2).
\end{multline*}
Let $\Delta(p,q)$ be this number. Since $i$ is even if and only if $p$ is odd, we must show that $(-1)^{p+1}\Delta(p,q)>0$ for $q\ge p+3$ and $(p,q)\ne(1,4)$. The quotients are defined, because $\dd(\{k\};n)>0$ for $2\le k\le n-1$: write $n,2,1$ at the places $k-1,k,k+1$ and the other letters in increasing order at the other places. The definition of $E$ also makes sense for $p\ge q$, and $E(p,q)=-E(q,p)$.

\subsection*{The case $p\ge9$: preparations}
\begin{lemma}\label{lem:loc}
Let $n\ge9$. Then
\begin{gather*}
1.762\le\frac{f_{n-3}}{f_n}\le1.779,\qquad 2.12\le\frac{f_{n-4}}{f_n}\le2.155,\\
-3.55\le\frac{s_{n-3}-s_n}{d_n}\le-2.6,\qquad 2.5\le\frac{s_{n-4}-s_n}{d_n}\le6.45,
\end{gather*}
and $|s_{n-j}-s_n|\le W_j|d_n|$ for $0\le j\le n$, where $W_j=\frac{47}{53}\bigl((\frac{100}{47})^j-1\bigr)$.
\end{lemma}
\begin{proof}
For $n=9,10,11$ we compute the four quotients. For $n\ge12$ the first two are products of three or four numbers $s_m\in[1.208,1.2115]$, and for the other two we use the formulas in the proof of Lemma~\ref{lem:U}. The last statement is checked for $n=9$. If it holds for $n$, then it holds for $n+1$, because $|d_n|\le\frac{100}{47}|d_{n+1}|$ and $W_{j+1}=\frac{100}{47}W_j+1$.
\end{proof}

For $9\le p<q$ let $e(p,q)=\dfrac{E(p,q)}{f_pf_qd_p}$. This is a positive number by Theorem~\ref{thm:sign}, and $(-1)^{p+1}E(p,q)=e(p,q)\,f_pf_q|d_p|$.

\begin{lemma}\label{lem:two}
Let $9\le p<q$, $s_p-s_q=z\,d_p$, and $d_q=\eta\,d_p$. Then
\begin{align*}
e(p,q)&\ge0.02419+0.08129\,z-0.030518\,\eta-0.00229\,|\eta|,\\
e(p,q)&\le0.03676+0.08125\,z-0.030448\,\eta+0.00229\,|\eta|.
\end{align*}
In particular, $e(p,q)\le0.0973$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:z} we have $0\le z\le0.53$, $|\eta|\le0.53$, and $z+\eta\ge0$, because $s_p-s_{q-1}=(z+\eta)d_p$. If $q=p+1$, then $\eta<0$, and otherwise $|\eta|\le0.53^2<0.31$. So $\eta\le0.31$ in all cases, and hence $1-z-\eta>0$ and $u_3+z+\eta<0$ below. We write, only in this proof, $a=s_p$, $b=s_q$, and for $j=3,4$
\[
F_j=\frac{f_{p-j}}{f_p},\quad G_j=\frac{f_{q-j}}{f_q},\quad u_j=\frac{s_{p-j}-s_p}{d_p},\quad v_j=\frac{s_{q-j}-s_q}{d_q}.
\]
Since $c_2=0$, the terms of $e(p,q)$ with $j+k\le4$ have the sum
\begin{gather*}
\frac z6-\frac{b(z+\eta)}{24}+\frac{a(1-z)}{24}-\frac{ab(1-z-\eta)}{120}+\frac{F_3(u_3+z)+G_3(z-v_3\eta)}{720}\\
-\frac{F_4(u_4+z)+G_4(z-v_4\eta)+F_3b(u_3+z+\eta)+aG_3(z-1-v_3\eta)}{5040}.
\end{gather*}
We use Lemma~\ref{lem:loc} and $1.208\le a,b\le1.2115$. In the terms without $v_j$, one factor has a fixed sign, and we insert the ends of the intervals; for the product $F_3b$ we use the interval $[2.128,2.156]$. In the terms with $v_j$ we use $G_3=1.7705\pm0.0085$, $G_4=2.1375\pm0.0175$, $aG_3=2.142\pm0.014$, $v_3=-3.075\pm0.475$, and $v_4=4.475\pm1.975$, and the following estimate: if $|A-A_0|\le\varepsilon$, $|Y-Y_0|\le\delta$, and $|Y|\le M$, then $|AY-A_0Y_0|\le A_0\delta+\varepsilon M$ for $A_0\ge0$. Here $A$ is $G_3$, $G_4$, or $aG_3$, and $Y$ is $z-v_3\eta$, $z-v_4\eta$, or $z-1-v_3\eta$. This gives bounds for the ten terms that are linear in $z$, $\eta$, and $|\eta|$. For the terms with $j+k\ge5$ we argue as in Section~\ref{sec:sign} with $W_j$ instead of $U_j$. By an exact computation, the sum of their absolute values is at most $0.0039$. If we add all bounds and round, we get the two inequalities. The last statement follows with $z\le0.53$ and $|\eta|\le0.53$.
\end{proof}

\begin{lemma}\label{lem:S}
Let $p\ge9$ and $q\ge p+3$. Then $S(p-1,q)>0$ and $S(p+1,q-2)\ge0.995\,S(p-1,q)$.
\end{lemma}
\begin{proof}
The four terms of $S(p-1,q)$ with $j,k\le1$ have the sum
\[
f_{p-1}f_q\left(\frac16-\frac{s_q}{24}-\frac{s_{p-1}}{24}+\frac{s_{p-1}s_q}{120}\right).
\]
The sum of the absolute values of the other terms is at most $0.0073\,f_{p-1}f_q$. We have $1.2\le s_{p-1}\le\frac{17}{14}$, by Proposition~\ref{prop:kappa} and, for $p=9$, by computing $s_8$. So we get $S(p-1,q)\ge0.07\,f_{p-1}f_q$. This is at least $0.084\,f_pf_q$, because $f_{p-1}=s_pf_p\ge1.208f_p$.

We have $S(p+1,q-2)=S(p-1,q)-E(p,q)-E(p+1,q-1)$. Moreover, $|d_p|\le|d_9|\le0.0018$ by Lemma~\ref{lem:z} and by computing $d_9$, $|d_{p+1}|\le0.53|d_p|$, and
\begin{equation}\label{eq:ff}
\frac{f_{p+1}f_{q-1}}{f_pf_q}=\frac{s_q}{s_{p+1}}\le1.003 .
\end{equation}
So Lemma~\ref{lem:two} gives
\[
|E(p,q)|+|E(p+1,q-1)|\le0.0973\,(1+1.003\cdot0.53)\cdot0.0018\,f_pf_q<0.0003\,f_pf_q<0.005\,S(p-1,q).\qedhere
\]
\end{proof}

\subsection*{The case $p\ge9$: conclusion}
By Theorem~\ref{thm:sign} and Lemma~\ref{lem:S}, it is enough to show that
\begin{equation}\label{eq:goal}
0.995\,(-1)^{p+1}E(p,q)>(-1)^{p+1}E(p+2,q-2).
\end{equation}
Let $X=f_pf_q|d_p|$, $\kappa=\kappa_p$, $\kappa'=\kappa_{p+1}$, and $\kappa''=\kappa_{p+2}$. All three are between $0.47$ and $0.53$.

Let $q=p+3$. In Lemma~\ref{lem:two} we have $z=\kappa(1-\kappa'(1-\kappa''))$ and $\eta=-\kappa\kappa'\kappa''<0$, so $-0.030518\,\eta-0.00229\,|\eta|=0.028228\,\kappa\kappa'\kappa''$. Since $\kappa'(1-\kappa'')\le0.2809$ and $\kappa'\kappa''\ge0.2209$, the left side of~\eqref{eq:goal} is at least $0.995\,(0.02419+0.0646\,\kappa)X$. The right side is $(-1)^{p+2}E(p+1,p+2)$. For the pair $(p+1,p+2)$ we have $z=\kappa'$ and $\eta=-\kappa'$. By Lemma~\ref{lem:two}, $e(p+1,p+2)\le0.03676+0.113988\cdot0.53<0.0972$. With~\eqref{eq:ff} we get the upper bound
\[
0.0972\,f_{p+1}f_{p+2}|d_{p+1}|\le0.0972\cdot1.003\,\kappa X\le0.0975\,\kappa X .
\]
Since $\kappa\le0.53$, inequality~\eqref{eq:goal} follows.

Let $q=p+4$. Then $E(p+2,q-2)=0$, and~\eqref{eq:goal} follows from Theorem~\ref{thm:sign}.

Let $q\ge p+5$. By the proof of Lemma~\ref{lem:z}, $z=\kappa(1-\kappa'(1-z''))$ with $z''\ge0.2209$, so $z\ge0.47\,(1-0.53\cdot0.7791)\ge0.275$. Also $|\eta|\le0.53^3<0.1489$. Hence the left side of~\eqref{eq:goal} is at least $0.995\cdot0.0415\,X$. By~\eqref{eq:ff}, applied to $(p,q)$ and to $(p+1,q-1)$, the right side is at most
\[
0.0973\,f_{p+2}f_{q-2}|d_{p+2}|\le0.0973\cdot1.003^2\cdot0.53^2X<0.028\,X .
\]

\subsection*{The case $p\le8$}
For $q\le27$ we compute $\Delta(p,q)$ exactly. Let $q\ge28$. As in Section~\ref{sec:sign}, each of the numbers
\[
\frac{S(p-1,q)}{f_q},\quad\frac{E(p,q)}{f_q},\quad\frac{S(p+1,q-2)}{f_{q-2}},\quad\frac{E(p+2,q-2)}{f_{q-2}}
\]
is a sum over $k$ of terms $\alpha_kf_{m-k}/f_m-\beta_kf_{m-k}s_{m-k}/f_m$ with $m=q$ or $m=q-2$, so $m\ge26$. The rational numbers $\alpha_k$ and $\beta_k$ depend only on $p$ and $k$, and $|\alpha_k|,|\beta_k|\le\frac{11}{(k+3)!}$, because the sums over $j$ have at most $p+3\le11$ terms. For $k\le8$ we use the intervals $[\ell^k,h^k]$ and $[\ell^{k+1},h^{k+1}]$, and the sum of the terms with $k\ge9$ has absolute value less than $10^{-6}$. So each of the four numbers is in an explicit interval with rational ends that depends only on $p$. We multiply $E(p,q)$ and $E(p+2,q-2)$ by $(-1)^{p+1}$ and divide $\Delta(p,q)$ by $f_qf_{q-2}$. An exact computation for $p=1,\dots,8$ shows that the intervals for the first three numbers are positive, and that the smallest value of the product of the second and the third is larger than the largest value of the product of the first and the fourth. So $(-1)^{p+1}\Delta(p,q)>0$. This completes the proof of Theorem~\ref{thm:quot}: the values for $(i,n)=(2,7)$ follow from Proposition~\ref{prop:formula}.

\section{The formal proof}\label{sec:lean}
\begin{sloppypar}
Theorems~\ref{thm:main} and~\ref{thm:quot} are formalized in Lean~4. The files are in the commit \texttt{43a3eb48b62632}\allowbreak\texttt{092e551dbde9d7}\allowbreak\texttt{4cf8a1a5a1c2} of the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The definitions and the main statements are as follows, with some symbols written in ASCII.
\end{sloppypar}
{\small
\begin{verbatim}
def ddSet {n : Nat} (p : Perm (Fin n)) : Finset Nat :=
  (range n).filter fun i => exists x y z : Fin n,
    (x : Nat) + 2 = i /\ (y : Nat) + 1 = i /\ (z : Nat) = i /\
      p y < p x /\ p z < p y

def dd (i n : Nat) : Nat :=
  (univ.filter fun p : Perm (Fin n) => ddSet p = {i}).card

theorem DoubleDescent.down_up_down_up (i n : Nat)
    (hi : 2 <= i) (hn : 2 * i < n) :
    (Even i -> dd (i + 1) n < dd i n) /\ (Odd i -> dd i n < dd (i + 1) n)

theorem DoubleDescent.quotient_pattern (i n : Nat)
    (hi : 2 <= i) (hn : 2 * (i + 1) < n) (h : Not (i = 2 /\ n = 7)) :
    (Even i -> dd (i + 1) n * dd (i + 2) n < dd i n * dd (i + 3) n) /\
    (Odd i -> dd i n * dd (i + 3) n < dd (i + 1) n * dd (i + 2) n)

theorem DoubleDescent.quotient_exception :
    dd 2 7 = 426 /\ dd 3 7 = 363 /\ dd 4 7 = 462 /\ dd 5 7 = 363
\end{verbatim}
}
\begin{sloppypar}
In Lean the letters and places start with $0$, but \texttt{ddSet} counts the places from $1$ as in this note. Lemma~\ref{lem:word} is \texttt{T\_eq} and \texttt{L\_eq}, and the reversed form of part~(b) is \texttt{R\_eq}. The independence of the blocks is \texttt{Pr\_mul}, equation~\eqref{eq:rec} is \texttt{fr\_eq} together with \texttt{f\_rec}, Proposition~\ref{prop:formula} is \texttt{dd\_eq}, and Proposition~\ref{prop:E} is \texttt{E\_split}. The induction step of Proposition~\ref{prop:kappa} is \texttt{Inv.step}, the two lemmas after it are \texttt{z\_bound}, \texttt{d\_le}, and \texttt{U\_bound}, and Theorem~\ref{thm:sign} is \texttt{sign}. The second theorem is stated without quotients. Lemma~\ref{lem:loc} is \texttt{loc} and \texttt{V\_bound}, Lemma~\ref{lem:two} is \texttt{E\_bd} and \texttt{E\_up}, the bound for $S(p-1,q)$ in Lemma~\ref{lem:S} is \texttt{S\_low}, and the two cases of Section~\ref{sec:quot} are \texttt{ratio\_large} and \texttt{ratio\_small}, with the finite computations \texttt{G4\_0}, \dots, \texttt{G4\_7}. The finite computations are done with rational numbers by \texttt{decide +kernel}, so they are checked by the Lean kernel.
\end{sloppypar}

The proof is in the files \path{Proofs/DdSeq.lean}, \path{Proofs/DdSign.lean}, \path{Proofs/DdCount.lean}, \path{Proofs/DdMain.lean}, and \path{Proofs/DdRatio.lean}. The file \path{Proofs/Check/DoubleDescent.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

We also compared the formula of Proposition~\ref{prop:formula} with a direct count for $n\le8$, and we checked Theorems~\ref{thm:main} and~\ref{thm:quot} with this formula for $n\le44$. We searched for earlier proofs on 26 December 2026 (papers that cite~\cite{zhu} or~\cite{hanni}, arXiv, Zenodo, GitHub, and the web) and found only the partial result in~\cite{hanni}.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic; Versions~1 and~3 were reviewed with Gemini, Google) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed. Version~1 quoted Conjecture~6.3 of~\cite{zhu} incorrectly, with the inverse quotients; this was corrected in Version~2. Theorem~\ref{thm:quot} is new in Version~3.

\end{document}